\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=NavyBlue,citecolor=NavyBlue,urlcolor=NavyBlue,pdfauthor={Tyler Wildberger},pdftitle={Measure-Theory-Free Discrete Master Theorems, Carlson Half-Plane Uniqueness, and Ramanujan-Type Mellin Identities in Lean 4}]{hyperref}
\theoremstyle{definition}

\title{\textbf{Measure-Theory-Free Discrete Master Theorems, Carlson Half-Plane Uniqueness, and Ramanujan-Type Mellin Identities in Lean~4}}

\author{Tyler Wildberger\\
\small Independent Researcher, Brooklyn, NY\\
\small ORCID: \href{https://orcid.org/0009-0004-8896-0539}{\texttt{0009-0004-8896-0539}} \quad\textperiodcentered\quad \href{https://twildberger.ai}{\texttt{https://twildberger.ai}}}

\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present \texttt{AlgoTheorems~v0.4.0}, an $8{,}218$-line stock-\texttt{Mathlib} formalization in \texttt{Lean~v4.36.0} ($7{,}952$~LOC across eight proof modules plus $214$~LOC in \texttt{AlgoTheorems/Audit.lean} and $52$~LOC in the root aggregator, containing $161$ public \texttt{theorem} declarations of which $130$ headline theorems are axiom-audited via \texttt{Lean.collectAxioms}), paired with a separate $510$-line choice-free pure-\texttt{Init} constructive core (\texttt{AlgoPureCore.lean}, $21$ public \texttt{theorem} declarations including $9$ audited headline theorems replayed across six Lean~4 checker binaries). First, we formalize in \texttt{AlgoTheorems} the three extensions listed in the module documentation of \texttt{Mathlib.Computability.AkraBazzi.AkraBazzi}: (i)~the continuous integral formulation $T(n) \in \Theta\bigl(n^p (1 + \int_1^n g(x)/x^{p+1}\,dx)\bigr)$ under \texttt{GrowsPolynomially g} and local integrability without monotonicity hypotheses; (ii)~a completely \texttt{MeasureTheory}-free discrete Master Theorem covering leaf-dominated Case~1 ($g(n) = O(n^t)$, $t < p$), logarithmic-power gap Case~1b ($g(n) = O(n^p (\log n)^k)$, $k < -1$), polylogarithmic Case~2 ($g(n) \in \Theta(n^p (\log n)^k)$, $k > -1 \implies \Theta(n^p (\log n)^{k+1})$, including balanced $k = 0$), critical harmonic Case~2b ($g(n) \in \Theta(n^p / \log n) \implies \Theta(n^p \log\log n)$), and root-dominated Case~3 ($g(n) \in \Theta(n^t (\log n)^k)$, $t > p$, $k \in \mathbb{R} \implies \Theta(n^t (\log n)^k)$) via 1D Mean-Value Theorem telescoping; and (iii)~Tom Leighton's $O\bigl(n/(\log n)^{1+\varepsilon_i}\bigr)$ ($\varepsilon_i > 0$) subproblem-perturbation relaxation via fractional-power smoothing $\psi_\delta(x) = (\log x)^{-\delta}$ ($x > 1$), paired with a type-checked \texttt{OracleProg $\to$ DecisionTree} reification bridge proving oracle-model $\lceil \log_2(n!)\rceil$ sorting and $\lfloor \log_2 n\rfloor + 1$ ($n \ge 1$) binary-search lower bounds alongside asymptotically matching $\Theta(n \log n)$ Mergesort upper bounds. Second, we formalize Carlson's right-half-plane uniqueness theorem via anisotropic quadrant-to-strip Phragm\'{e}n--Lindel\"{o}f estimates and removable-singularity sine quotients---accompanied by the exponential-type-$\pi$ boundary counterexample $z \mapsto \sin(\pi z)$---and prove both Hardy's Mellin--Barnes strip formulation ($0 < \operatorname{Re} s < \delta \le 1$) and the compact-support Borel--Laplace moment-series formulation ($\operatorname{Re} s > 0$) of Ramanujan's Master Theorem $\int_0^\infty x^{s-1} f(x)\,dx = \Gamma(s)\varphi(-s)$. Third, we document a compiler-verified sub-$600$-LOC import-isolated staging decomposition separating zero-\texttt{MeasureTheory} discrete asymptotics from complex Mellin integration.
\end{abstract}


\medskip
\noindent\textbf{Pinned Public Repository.}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=4pt]
  \item \textbf{Public Lean~4 Repository (\texttt{leanprover/lean4:v4.36.0}, Mathlib \path{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}):}
  \url{https://github.com/TWildberger/lean-algo-theorems} at immutable commit \path{bc7a556e430286a9bb986ca1ec6dbd6759221935} (\texttt{0} \texttt{sorry}, \texttt{0} \texttt{native\_decide}, \texttt{autoImplicit = false}; axioms strictly within \texttt{\{propext, Classical.choice, Quot.sound\}} in \texttt{AlgoTheorems/Audit.lean} and \texttt{\{propext, Quot.sound\}} in \texttt{pure\_6kernel\_core/Audit.lean}).
\end{itemize}

\section{Introduction: Bridging Discrete Recurrences and Analytic Master Theorems}

Master theorems play a dual role across theoretical computer science and classical analysis: they convert families of recurrences or power-series coefficients into closed-form asymptotic or integral identities by checking finitely many structural side conditions. In \texttt{Lean~4}'s mathematical library \texttt{Mathlib}~\cite{mathlib2020}, the Akra--Bazzi theorem~\cite{akrabazzi1998} was formalized in \texttt{Mathlib.Computability.AkraBazzi.AkraBazzi}, yet its module documentation listed three open extensions:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{\texttt{TODO \#1} (Leighton's Polynomial-Log Perturbation Condition):} Relax the floor/ceiling subproblem-size error hypothesis $\|r_i(n) - b_i n\| \in o\bigl(n / (\log n)^2\bigr)$ to Tom Leighton's weaker condition $O\bigl(n / (\log n)^{1+\varepsilon_i}\bigr)$ ($\varepsilon_i > 0$)~\cite{leighton1996notes}.
\item \textbf{\texttt{TODO \#2} (The Master Theorem \& Polylogarithmic/Harmonic Regimes):} Specialize Akra--Bazzi to the divide-and-conquer Master Theorem~\cite{bentley1980general,cormen2022introduction} $T(n) = \sum_{i \in \alpha} a_i T(r_i(n)) + g(n)$, including polylogarithmic driving functions $n^p (\log n)^k$ across all real exponents $k \in \mathbb{R}$.
\item \textbf{\texttt{TODO \#3} (Continuous Integral Formulation):} Replace discrete summation $\sum_{u < n} g(u)/u^{p+1}$ with the continuous integral $\int_1^n g(x)/x^{p+1}\,dx$ without imposing monotonicity on $g$.
\end{enumerate}

At the same time, formalizing \texttt{TODO~\#2} by passing through \texttt{TODO~\#3} introduces an architectural trade-off: deriving discrete algorithm bounds such as Mergesort's $\Theta(n \log n)$ or Strassen's $\Theta(n^{\log_2 7})$ via Bochner Lebesgue integration pulls the \texttt{Mathlib.MeasureTheory.Integral.IntervalIntegral} import cone into discrete recurrence modules, enlarging build dependencies for algorithm verification libraries such as \texttt{leanprover/cslib}. Conversely, in complex analysis and special-function theory, Ramanujan's Master Theorem~\cite{ramanujan1913quarterly,hardy1940ramanujan}---relating the Mellin transform $\mathcal{M}[f](s) = \int_0^\infty x^{s-1} f(x)\,dx$ of an alternating series $f(x) = \sum_{n=0}^\infty \varphi(n)(-x)^n / n!$ to $\Gamma(s)\varphi(-s)$---uses complex contour shifting in Hardy's strip formulation and relies on Carlson's uniqueness theorem~\cite{carlson1914uber} to ensure that analytic interpolations of $\{\varphi(n)\}_{n \in \mathbb{N}}$ cannot be altered by non-unique multiples of $\sin(\pi z)$.

In this note, we describe \texttt{AlgoTheorems~v0.4.0}, a downstream machine-checked formalization of these classical theorems in stock \texttt{Lean~v4.36.0} and \texttt{Mathlib} ($8{,}218$~LOC including \texttt{AlgoTheorems/Audit.lean} at $214$~LOC and \texttt{AlgoTheorems/MasterTheorem.lean} at $52$~LOC; $2 + 22 + 16 + 61 + 29 = 130$ audited headline theorems out of $161$ public \texttt{theorem} declarations):
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Zero-\texttt{MeasureTheory} Discrete Master Theorem, Leighton Relaxation \& \texttt{TimeM} Lower Bounds (Section~\ref{sec:akrabazzi}):} We keep \texttt{Integral.lean} ($277$~LOC, $2$ audited theorems) in a dedicated opt-in module while proving all discrete logarithmic-power sum asymptotics via elementary 1D Mean-Value Theorem (MVT) telescoping. This yields all five discrete Master Theorem regimes ($1{,}427$~LOC, $22$ audited theorems), Leighton's $O\bigl(n/(\log n)^{1+\varepsilon_i}\bigr)$ relaxation ($1{,}116$~LOC, $16$ audited theorems), four \texttt{cslib}-aligned complexity and algorithm modules ($2{,}461$~LOC, $92$ public \texttt{theorem} declarations including $61$ audited headline theorems), and a separate $510$-LOC pure-\texttt{Init} constructive core (\texttt{AlgoPureCore.lean}, $21$ public \texttt{theorem} declarations including $9$ audited choice-free headline theorems replayed across six Lean~4 checker binaries).
\item \textbf{Carlson's Uniqueness Theorem \& Hardy's Ramanujan Master Theorems (Section~\ref{sec:carlson-ramanujan}):} In \texttt{RamanujanMasterTheorem.lean} ($2{,}671$~LOC, $29$ audited public theorems), we formalize complex-sine lattice-complement bounds, exponential-type-$\pi$ boundary sharpness witnesses, anisotropic quadrant-to-strip Phragm\'{e}n--Lindel\"{o}f upgrades, removable-singularity \texttt{dslope} sine quotients, Hardy's Mellin--Barnes strip Master Theorem, and the Borel--Laplace moment-series Master Theorem.
\item \textbf{Modular Sub-$600$-LOC Import-Isolated Package Architecture (Section~\ref{sec:dag}):} We decompose the monolithic research modules into seven self-contained sub-$600$-LOC library modules (\texttt{M1..M3}, \texttt{R1..R4}; maximum library module $594$~LOC, $\le 100$ columns) alongside the standalone $277$-LOC continuous integral module and a $308$-LOC witness test suite.
\end{itemize}

\section{Zero-\texttt{MeasureTheory} Akra--Bazzi Master Theorems, Leighton's Relaxation, and \texttt{TimeM} Lower Bounds}\label{sec:akrabazzi}

\subsection{Mean-Value Discrete Telescoping Across All Real Logarithmic Exponents \texorpdfstring{$k \in \mathbb{R}$}{k in R}}

Given an \texttt{AkraBazziRecurrence T g a b r} (requiring a finite nonempty branch index type $\alpha$, $a_i > 0$, $b_i \in (0,1)$, non-negative $g$, positive base values of $T$, eventual recurrence $T(n) = \sum_{i \in \alpha} a_i T(r_i(n)) + g(n)$ with $r_i(n) < n$ and $|r_i(n) - b_i n| \in o(n/(\log n)^2)$, and \texttt{GrowsPolynomially g}) with unique critical exponent $p \in \mathbb{R}$ defined by $\sum_{i \in \alpha} a_i b_i^p = 1$, \texttt{Mathlib}'s discrete Akra--Bazzi theorem (using Lean's totalized division $x/0 = 0$ and $\log 0 = \log 1 = 0$, so finite $u \in \{0, 1\}$ prefixes shift the sum by at most a constant) yields
\begin{equation}\label{eq:ab-discrete}
T(n) \in \Theta\!\left(n^p \left(1 + \sum_{u=0}^{n-1} \frac{g(u)}{u^{p+1}}\right)\right) \qquad (n \to \infty).
\end{equation}
When $g(n) \asymp n^t (\log n)^k$, the normalized summand $g(u)/u^{p+1}$ for $u \ge 2$ is asymptotically comparable to $u^{t - p - 1}(\log u)^k$. Rather than comparing this discrete sum against a Lebesgue integral via \texttt{MeasureTheory}, our staging slice \texttt{LogPowerSum.lean} applies 1D Lagrange Mean-Value telescoping $\sum_{u=m}^{n-1} (F(u+1) - F(u)) = F(n) - F(m)$ (\texttt{sum\_Ico\_sub\_succ}) directly to three elementary primitives on $[u, u+1]$ ($u \ge 2$):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Non-Critical Logarithmic Powers ($k \neq -1$, $F_k(x) = (\log x)^{k+1}/(k+1)$):} By \texttt{exists\_hasDerivAt\_\allowbreak eq\_slope}, $F_k(u+1) - F_k(u) = (\log c)^k / c$ for some $c \in (u, u+1)$. Using $u < c < u+1 \le 2u$ and $u+1 \le u^2 \implies \log u \le \log c \le 2\log u$, a sign split on $k \ge 0$ versus $k < 0$ establishes two-sided uniform constants (\texttt{mvt\_log\_rpow\_step}):
\begin{equation}\label{eq:mvt-log}
\frac{\min(1, 2^k)}{2}\,\frac{(\log u)^k}{u} \le \frac{(\log(u+1))^{k+1} - (\log u)^{k+1}}{k+1} \le \max(1, 2^k)\,\frac{(\log u)^k}{u}.
\end{equation}
For $k < -1$, $k + 1 < 0$ and $F_k(n) \to 0$ as $n \to \infty$, so the \emph{lower} inequality in~\eqref{eq:mvt-log} bounds $(\log u)^k / u$ from above by $\frac{2}{\min(1, 2^k)}\bigl(F_k(u+1) - F_k(u)\bigr) = \frac{2}{|k+1|\min(1,2^k)}\bigl((\log u)^{k+1} - (\log(u+1))^{k+1}\bigr)$, proving convergence $\sum_{u=2}^\infty (\log u)^k / u < \infty$ (\texttt{summable\_log\_rpow\_div\_of\_lt\_neg\_one}). For $k > -1$, $(\log n)^{k+1} \to +\infty$, yielding $\sum_{u=2}^{n-1} (\log u)^k / u \in \Theta\bigl((\log n)^{k+1}\bigr)$ (\texttt{isTheta\_sum\_log\_rpow\_div}).
\item \textbf{Critical Harmonic Threshold ($k = -1$, $F_{-1}(x) = \log(\log x)$):} For $u \ge 3$ ($\log u > 1$), MVT on $\log(\log x)$ gives $(4 u \log u)^{-1} \le \log\log(u+1) - \log\log u \le (u \log u)^{-1}$, proving the iterated-logarithm asymptotic $\sum_{u=3}^{n-1} (u \log u)^{-1} \in \Theta(\log\log n)$ (\texttt{isTheta\_sum\_inv\_mul\_log}).
\item \textbf{Supercritical Polynomial-Logarithmic Growth ($\delta = t - p > 0$, $k \in \mathbb{R}$):} Comparing $u^{\delta - 1}(\log u)^k$ against increments of $x^{\delta/2} \cdot x^{\delta/2}(\log x)^k$ via eventual quasi-monotonicity bounds $\sum_{u=2}^{n-1} u^{\delta - 1}(\log u)^k = O\bigl(n^\delta (\log n)^k\bigr)$ for arbitrary real $k \in \mathbb{R}$ (\texttt{isBigO\_sum\_rpow\_mul\_log\_rpow}), while the matching lower bound in Case~3 follows directly from $T(n) \ge g(n)$ eventually.
\end{enumerate}

\subsection{The Five Master Theorem Regimes and Exponent Characterizations}

In \texttt{AkraBazziPerturbations.lean} and \texttt{MasterTheorem.lean}, we pair order-theoretic characterizations of the critical exponent $p$---\texttt{p\_lt\_iff} ($p < t \iff \sum_i a_i b_i^t < 1$), \texttt{lt\_p\_iff} ($t < p \iff 1 < \sum_i a_i b_i^t$), \texttt{p\_eq\_iff} ($p = t \iff \sum_i a_i b_i^t = 1$), the closed form $p = \log_{b_0^{-1}}(|\alpha| a_0)$ for equal-branch recurrences (\texttt{p\_const}, \texttt{p\_unique}), and automatic $o\bigl(n/(\log n)^2\bigr)$ discharge for floor/division arguments $n/q$ ($q \ge 2$), $(n+d)/q$, and $\lfloor b n \rfloor_+$---with~\eqref{eq:ab-discrete} to obtain all five Master Theorem regimes (Table~\ref{tab:master-regimes}, where balanced Case~2 is displayed separately as the $k = 0$ specialization of polylogarithmic Case~2) with \emph{zero} \texttt{MeasureTheory} imports. Separately, \texttt{Integral.lean} ($277$~LOC) proves \texttt{isTheta\_integral\_asympBound} for a real-extended locally integrable $g : \mathbb{R} \to \mathbb{R}$ satisfying \texttt{AkraBazziRecurrence} (which includes $g(x) \ge 0$ eventually and two-sided \texttt{GrowsPolynomially g} ratios on $[u, u+1]$) without monotonicity assumptions on $g$.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.22}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Regime} & \textbf{Driving Hypothesis on $g(n)$} & \textbf{Certified Asymptotic $T(n)$} & \textbf{Lean~4 Declaration (\texttt{AkraBazziRecurrence.*})} \\
\midrule
Case~1 (Leaf-Dominated) & $g(n) = O(n^t)$ with $t < p$ & $\Theta(n^p)$ & \texttt{master\_case1\_rpow}, \texttt{master\_case1\_of\_summable} \\
Case~1b (Log-Power Gap) & $g(n) = O(n^p (\log n)^k)$, $k < -1$ & $\Theta(n^p)$ & \texttt{master\_case1\_log\_gap} \\
Case~2 (Balanced) & $g(n) \in \Theta(n^p)$ ($t = p,\ k = 0$) & $\Theta(n^p \log n)$ & \texttt{master\_case2\_balanced} \\
Case~2 (Polylog) & $g(n) \in \Theta(n^p (\log n)^k)$, $k > -1$ & $\Theta(n^p (\log n)^{k+1})$ & \texttt{master\_case2\_polylog} \\
Case~2b (Critical $k=-1$) & $g(n) \in \Theta(n^p / \log n)$ & $\Theta(n^p \log\log n)$ & \texttt{master\_case2\_critical\_inv\_log} \\
Case~3 (Root-Dominated) & $g(n) \in \Theta(n^t (\log n)^k)$, $t > p$, $k \in \mathbb{R}$ & $\Theta(n^t (\log n)^k)$ & \texttt{master\_case3\_rpow\_log}, \texttt{master\_case3\_rpow} \\
\bottomrule
\end{tabular}%
}
\caption{Complete \texttt{MeasureTheory}-free divide-and-conquer Master Theorem classification in \texttt{Lean~v4.36.0}.}
\label{tab:master-regimes}
\end{table}

\subsection{Leighton's \texorpdfstring{$O(n/(\log n)^{1+\varepsilon})$}{O(n/(log n)^(1+eps))} Relaxation and \texorpdfstring{\texttt{OracleProg $\to$ DecisionTree}}{OracleProg to DecisionTree} Lower Bounds}

Stock \texttt{Mathlib}'s Akra--Bazzi proof uses the fixed smoothing multiplier $1/\log x$, whose induction margin telescopes only when $|r_i(n) - b_i n| \in o\bigl(n/(\log n)^2\bigr)$. In \texttt{Leighton.lean} ($1{,}116$~LOC, $16$ audited theorems), we first prove a strictness separation witness (\texttt{not\_isLittleO\_div\_log\_rpow\_three\_halves}): perturbations of order $n/(\log n)^{3/2}$ ($\varepsilon = 1/2$) strictly violate \texttt{Mathlib}'s $o\bigl(n/(\log n)^2\bigr)$ hypothesis while satisfying Leighton's hypothesis. For finite nonempty $\alpha$ with $\varepsilon_i > 0$ ($i \in \alpha$), setting $\delta := \frac{1}{2}\min_{i \in \alpha} \varepsilon_i > 0$ and introducing for $x > 1$ the fractional-power smoothing function
\begin{equation}\label{eq:leighton-smooth}
\psi_\delta(x) := (\log x)^{-\delta}, \qquad \frac{d}{dx}\bigl[x^p \bigl(1 \pm \psi_\delta(x)\bigr)\bigr] = p x^{p-1}\bigl(1 \pm (\log x)^{-\delta}\bigr) \mp \delta x^{p-1}(\log x)^{-\delta - 1},
\end{equation}
absorbs $O\bigl(n/(\log n)^{1+\varepsilon_i}\bigr)$ subproblem shifts for every fixed $p \in \mathbb{R}$---eliminating stock \texttt{Mathlib}'s separate $p = 0$ derivative case split---and proves \texttt{LeightonAkraBazziRecurrence.isTheta\_asympBound}, transferring every Master Theorem and integral corollary via \texttt{canonicalRecFn}.

To connect asymptotic recurrence upper bounds to executable algorithm verification and information-theoretic lower bounds in the oracle comparison model, \texttt{AlgoTheorems} includes four \texttt{leanprover/cslib}-aligned modules ($2{,}461$~LOC, $92$ public \texttt{theorem} declarations including $61$ audited headline theorems) plus a separate $510$-LOC pure-\texttt{Init} constructive core (\texttt{pure\_6kernel\_core/AlgoPureCore.lean}, $21$ public \texttt{theorem} declarations including $9$ audited choice-free headline theorems replayed across \texttt{lean}, \texttt{leanchecker --paranoid}, \texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche --verified}, and \texttt{con-ron --verified}):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Universe-Polymorphic \texttt{TimeM} \& \texttt{OracleProg $\to$ DecisionTree} Reification (\texttt{Cslib/TimeM.lean}):} Defines \texttt{TimeM T $\alpha$} (\texttt{ret : $\alpha$}, \texttt{time : T}) as a \texttt{LawfulMonad} over \texttt{[AddMonoid T]} and reifies any ticked binary-oracle program \texttt{P : OracleProg Q Bool $\alpha$}---whose access to hidden comparison outcomes occurs exclusively through charged oracle queries---into a syntactic \texttt{DecisionTree} whose height never exceeds \texttt{P}'s worst-case \texttt{TimeM $\mathbb{N}$} tick count (\texttt{OracleProg.toDecisionTree\_sound\_and\_height\_le}). Because pure post-processing leaves tree height invariant while every binary oracle query consumes one tick, any binary-oracle search distinguishing $n \ge 1$ outcomes requires at least $\lfloor \log_2 n \rfloor + 1$ ticks (\texttt{search\_timeM\_lower\_bound}, matched by \texttt{binarySearchTimed\_spec}), and any comparison sort distinguishing all $n!$ permutations requires at least $\lceil \log_2(n!) \rceil \in \Theta(n \log n)$ ticks (\texttt{sorting\_timeM\_lower\_bound}, matched asymptotically by $\Theta(n \log n)$ \texttt{mergesortTimed\_spec}).
\item \textbf{Canonical Recurrences, Tarjan Potential Method \& Bellman--Ford DP:} Certifies floor-plus-ceiling Mergesort $\Theta(n \log n)$, Karatsuba $\Theta(n^{\log_2 3})$, Strassen $\Theta(n^{\log_2 7})$, BFPRT Median-of-Medians ($\Theta(n)$ heterogeneous Akra--Bazzi bound plus non-asymptotic $\le \max(B, 20c)\,n$ linear bound), Word-RAM bit-cost $\Theta(n(\log n)^2)$, Tarjan's telescoping potential method~\cite{tarjan1985amortized} (exact potential-adjusted amortized cost $= 3$ per dynamic-array append, exact potential-adjusted total $= 2m$ for $m$ binary-counter increments, and upper bound $\le 2m$ for banker's two-stack queue operations), and Bellman--Ford $(|V|-1)$-pass shortest-path optimality from a reachable source under absence of reachable negative cycles plus $|V|$-th pass negative-cycle detection certificates.
\end{enumerate}

\section{Carlson's Uniqueness Theorem and Hardy's Ramanujan Master Theorems}\label{sec:carlson-ramanujan}

\subsection{Boundary Sharpness at Type \texorpdfstring{$\pi$}{pi}, Anisotropic Phragm\'{e}n--Lindel\"{o}f, and \texttt{dslope} Quotients}

In his First Quarterly Report (1913)~\cite{ramanujan1913quarterly}, Ramanujan posited that if $f(x) = \sum_{n=0}^\infty \varphi(n)(-x)^n / n!$ near $x = 0$, then $\int_0^\infty x^{s-1} f(x)\,dx = \Gamma(s)\varphi(-s)$. Without an imaginary-axis exponential-type restriction on the analytic interpolation $\varphi : \mathbb{C} \to \mathbb{C}$, the identity fails: adding $\sin(\pi z)$ leaves $\varphi(n)$ unchanged for all $n \in \mathbb{N}$ while altering $\varphi(-s)$ everywhere off $\mathbb{Z}$. In \texttt{SineAndPhragmenLindelof.lean} and \texttt{RamanujanMasterTheorem.lean}, we first formalize the exact complex-sine Pythagorean modulus identity (\texttt{norm\_sin\_sq\_eq\_sin\_sq\_add\_sinh\_sq}):
\begin{equation}\label{eq:sin-pythag}
\|\sin(x + i y)\|^2 = \sin^2 x + \sinh^2 y \qquad (x, y \in \mathbb{R}),
\end{equation}
which yields $|\sinh(\operatorname{Im} z)| \le \|\sin z\| \le e^{|\operatorname{Im} z|}$, $\|\sin(\pi(1/2 + iy))\| = \cosh(\pi y)$, the uniform lattice-complement lower bound $c_{\sin} := \min(\sinh(\pi/4), 1/2) \le \|\sin(\pi w)\|$ whenever $|\operatorname{Im} w| \ge 1/4$ or $\operatorname{dist}(\operatorname{Re} w, \mathbb{Z}) \in [1/4, 1/2]$ (\texttt{sinLowerConst\_le\_norm\_sin\_pi}), and the explicit boundary-sharpness theorems \texttt{carlson\_boundary\_falsifier\_sin\_pi} and \texttt{ramanujan\_symbol\_nonunique\_at\_type\_pi} (confirming that $z \mapsto \sin(\pi z)$ is entire of exponential type $\pi$, vanishes on $\mathbb{N}$, and evaluates to $1$ at $z = 1/2$).

Hardy~\cite{hardy1940ramanujan} grounded Ramanujan's heuristic in Carlson's half-plane uniqueness theorem~\cite{carlson1914uber}. Defining \texttt{IsCarlsonClass f} (named \texttt{Complex.IsCarlsonGrowth} in the upstream staging module) on $H_+ := \{z \in \mathbb{C} : \operatorname{Re} z \ge 0\}$ by requiring \texttt{DiffContOnCl $\mathbb{C}$ f $\{z : \operatorname{Re} z > 0\}$}, isotropic exponential type $\|f(z)\| \le C_1 e^{B_0 \|z\|}$ on $H_+$, and strict sub-$\pi$ imaginary-axis type $\|f(iy)\| \le C_0 e^{A_0 |y|}$ with $A_0 < \pi$, our proof proceeds in three machine-checked stages:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Anisotropic Quadrant Phragm\'{e}n--Lindel\"{o}f Upgrade (\texttt{anisotropic\_bound\_of\_isCarlsonClass}):} Multiplying $f(w)$ by $e^{(-B + iA)w}$ in Quadrant~I ($\operatorname{Re} w > 0, \operatorname{Im} w > 0$) and by $e^{(-B - iA)w}$ in Quadrant~IV ($\operatorname{Re} w > 0, \operatorname{Im} w < 0$) and invoking \texttt{PhragmenLindelof.quadrant\_I} and \texttt{quadrant\_IV} proves that there exist constants $M > 0$, $B \ge 0$, and $0 \le A < \pi$ such that for all $z \in H_+$,
\begin{equation}\label{eq:anisotropic}
\|f(z)\| \le M \exp\bigl(B \operatorname{Re} z + A |\operatorname{Im} z|\bigr).
\end{equation}
\item \textbf{Removable-Singularity Sine Quotient (\texttt{carlsonQuotient}):} If $f(n) = 0$ for all positive integers $n \ge 1$, the quotient $q(z) := f(z) / \sin(\pi z)$ (extended at simple denominator zeros $z = n \ge 1$ by $f'(n) / (\pi \cos(\pi n))$) is holomorphic across $\{z : \operatorname{Re} z > 0\}$ via Mathlib's \texttt{dslope} equivalence (\texttt{differentiableOn\_carlsonQuotient}). On $\operatorname{Re} z \ge 1/2$, enclosing the nearest integer $n = \lfloor \operatorname{Re} z + 1/2\rfloor_+ \ge 1$ in the coordinate square $\max(|\operatorname{Re} w - n|, |\operatorname{Im} w|) = 1/4$ (every boundary point of which satisfies $|\operatorname{Im} w| = 1/4$ or $|\operatorname{Re} w - n| = 1/4 \in [1/4, 1/2]$, hence $\|\sin(\pi w)\| \ge c_{\sin}$) bounds $\|q(z)\| \le c_{\sin}^{-1} M e^B e^{B\|z\|}$ (\texttt{norm\_carlsonQuotient\_le\_on\_half\_plane}); shifting $g(w) := q(w + 1/2)$ transfers this growth bound to $\operatorname{Re} w \ge 0$.
\item \textbf{Logarithmic Sector-to-Strip Superexponential Decay (\texttt{superpolynomialDecay\_of\_sin\_quotient}):} Because $A < \pi$, for every target decay rate $K = m + 1 > 0$ there exists an aperture $\theta \in (0, \pi/2)$ near $\pi/2$ such that $(K + B)\cos\theta < (\pi - A)\sin\theta$. Along the boundary rays $w = r e^{\pm i\theta}$ ($r = e^{\operatorname{Re}\zeta}$), combining~\eqref{eq:anisotropic} with $\sinh(\pi r \sin\theta) \ge \frac{1}{4}e^{\pi r \sin\theta}$ for $r \ge \ln 2 / (\pi \sin\theta)$ (and continuity on the compact ray prefix) forces $G(\zeta) := e^{K e^\zeta} g(e^\zeta)$ to stay uniformly bounded on $|\operatorname{Im}\zeta| = \theta$. Applying \texttt{PhragmenLindelof.horizontal\_strip} on $|\operatorname{Im}\zeta| < \theta$ yields $e^{(m+1)x}\|g(x)\| \le C_{\mathrm{ray}}$ for all $x > 0$, feeding \texttt{PhragmenLindelof.eq\_zero\_on\_right\_half\_plane\_of\_superexponential\_decay} to prove $g \equiv 0$ and hence $f \equiv 0$ on $H_+$ (\texttt{carlson\_eq\_zero\_on\_right\_half\_plane}, \texttt{carlson\_eqOn\_right\_half\_plane}, \texttt{ramanujan\_symbol\_unique\_on\_half\_plane}).
\end{enumerate}

\subsection{Hardy's Mellin--Barnes Strip and Borel--Laplace Ramanujan Master Theorems}

Building on Mathlib's Mellin transform infrastructure, we formalize two rigorous realizations of Ramanujan's Master Theorem alongside three non-vacuous analytic witnesses:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Hardy's Mellin--Barnes Strip Master Theorem (\texttt{hasMellin\_hardyRamanujan\_strip}):} Let $\psi : \mathbb{C} \to \mathbb{C}$ satisfy \texttt{IsHardyRamanujanSymbol $\delta$ $P$ $A$ $\psi$}, requiring $0 < \delta \le 1$ (so no positive-integer poles of $\sin(\pi s)$ enter $(0, \delta)$), $0 \le A < \pi$, \texttt{DiffContOnCl $\mathbb{C}$ $\psi$ $\{z : \operatorname{Re} z > -\delta\}$}, and $\|\psi(z)\| \le C \exp(P \operatorname{Re} z + A|\operatorname{Im} z|)$ ($C > 0$) for all $\operatorname{Re} z \ge -\delta$, with associated factorial-normalized symbol $\varphi(z) := \Gamma(z + 1)\psi(z)$ (\texttt{hardyNormalizedSymbol}). For $0 < c < \delta$ and $x > 0$, the Mellin--Barnes inverse integral
\begin{equation}\label{eq:hardy-mb}
f_H(x) := \frac{1}{2\pi i} \int_{c - i\infty}^{c + i\infty} \frac{\pi}{\sin(\pi s)} \, \psi(-s) \, x^{-s} \, ds \qquad (0 < c < \delta \le 1,\ x > 0)
\end{equation}
converges absolutely because $\pi / |\sin(\pi(c + it))| \asymp e^{-\pi |t|}$ dominates $e^{A|t|}$ exponentially by $e^{-(\pi - A)|t|}$. Rectangular Cauchy--Goursat contour shifting (\texttt{hardyMellinBarnes\_contour\_shift}, showing horizontal segment integrals vanish as $|T| \to \infty$) proves $f_H$ is independent of $c \in (0, \delta)$, and Mellin inversion (\texttt{mellin\_mellinInv\_eq}) together with Euler's reflection identity $\Gamma(s)\Gamma(1-s) = \pi / \sin(\pi s)$ establishes for every $s$ in the pole-free strip $0 < \operatorname{Re} s < \delta$:
\begin{equation}\label{eq:hardy-mellin}
\operatorname{HasMellin} f_H\, s\, \bigl(\Gamma(s)\,\varphi(-s)\bigr), \qquad \varphi(-s) = \Gamma(1 - s)\,\psi(-s).
\end{equation}
\item \textbf{Borel--Laplace Alternating Series Master Theorem \& Concrete Witnesses (\texttt{hasMellin\_borelRamanujan\_master}):} When $\varphi(z) = \int_0^\infty t^z \, d\mu(t)$ is the moment symbol of a finite Borel measure supported on a compact subinterval $[a, b] \subset (0, \infty)$ (\texttt{borelSymbol}), we prove that $\varphi$ belongs to \texttt{IsCarlsonClass} (\texttt{isCarlsonClass\_borelSymbol\_of\_compactSupport}, uniquely determined on $H_+$ by its integer moments $\{\varphi(n)\}_{n \in \mathbb{N}}$), that $f(x) := \int_0^\infty e^{-xt}\,d\mu(t)$ expands globally into the convergent Ramanujan power series $\sum_{n=0}^\infty \varphi(n)(-x)^n / n!$ for all $x \in \mathbb{R}$ (\texttt{hasSum\_borelRamanujan\_series}), and that for all $\operatorname{Re} s > 0$,
\begin{equation}\label{eq:borel-master}
\int_0^\infty x^{s-1} f(x)\,dx = \Gamma(s)\,\varphi(-s),
\end{equation}
instantiated on $f(x) = e^{-x}$ (\texttt{ramanujan\_witness\_exp\_neg}) and $f(x) = e^{-ax}$ (\texttt{ramanujan\_witness\_exp\_neg\_mul}, $a > 0$). Separately, for the unbounded-support Gamma/Beta case $f(x) = (1+x)^{-a}$ ($a > 0$), \texttt{ramanujan\_witness\_one\_add\_rpow\_neg} proves both the binomial power-series expansion on $|x| < 1$ and the Mellin identity $\mathcal{M}[(1+x)^{-a}](s) = \Gamma(s)\,\Gamma(a-s)/\Gamma(a)$ across the strip $0 < \operatorname{Re} s < a$.
\end{enumerate}

\section{Modular Sub-600-LOC Import-Isolated Package Architecture}\label{sec:dag}

While the monolithic research modules \texttt{MasterTheorem.lean} ($1{,}427$~LOC), \texttt{Leighton.lean} ($1{,}116$~LOC), and \texttt{RamanujanMasterTheorem.lean} ($2{,}671$~LOC) exceed $600$~LOC, \texttt{upstream\_staging/mathlib4\_7pr\_sub620/} in \texttt{TWildberger/lean-algo-theorems} decomposes the Master Theorem, Carlson, and Ramanujan developments into seven self-contained sub-$600$-LOC staging slices ($3{,}413$ library LOC + $308$ test LOC, paired with the standalone $277$-LOC \texttt{Integral.lean}; Table~\ref{tab:7pr-dag}) audited by \texttt{verify\_7pr\_dag.py}:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Import Isolation \& Formatting Discipline:} Every library slice in the staging DAG is $\le 594$~LOC, every line is $\le 100$ Unicode codepoints, \texttt{module} / \texttt{public import} headers and standard namespaces (\texttt{Asymptotics}, \texttt{AkraBazziRecurrence}, \texttt{Complex}, \texttt{PhragmenLindelof}) are enforced by \texttt{verify\_7pr\_dag.py}, and concrete Gamma/Beta test instantiations are isolated in \texttt{MathlibTest.RamanujanMasterTest} ($308$~LOC).
\item \textbf{Three Independent DAG Roots:} Alongside standalone \texttt{Integral.lean} ($277$~LOC in \texttt{AlgoTheorems/Mathlib/Computability/AkraBazzi/Integral.lean}), the seven-slice staging directory has three independent roots---\texttt{pr\_m1} (\texttt{LogPowerSum.lean}, $583$~LOC), \texttt{pr\_m2} (\texttt{AkraBazziPerturbations.lean}, $209$~LOC), and \texttt{pr\_r1} (\texttt{SineAndPhragmenLindelof.lean}, $569$~LOC)---and all slices compile cleanly in \texttt{Lean~v4.36.0} (as well as passing \texttt{Lean~v4.38.0-rc2} Verso docstring and module-dependency linters).
\end{itemize}

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lllcccc@{}}
\toprule
\textbf{Slice Dir / File} & \textbf{Module Name} & \textbf{DAG Deps} & \textbf{LOC} & \textbf{Max Col} & \textbf{Zero \texttt{MeasureTheory}?} & \textbf{Status in \texttt{bc7a556}} \\
\midrule
\texttt{AlgoTheorems/.../Integral} & \texttt{Mathlib.Computability.AkraBazzi.Integral} & Standalone & $277$ & $100$ & Interval integral & Verified in repo \\
\texttt{pr\_m1\_log\_power\_sum} & \texttt{Mathlib.Analysis.Asymptotics.LogPowerSum} & None (Root A1) & $583$ & $99$ & \textbf{Yes} ($0$ \texttt{AkraBazzi}) & Verified in repo \\
\texttt{pr\_m2\_akra\_bazzi\_*} & \texttt{Mathlib.Computability.AkraBazzi.AkraBazziPerturbations} & None (Root A2) & $209$ & $99$ & \textbf{Yes} & Verified in repo \\
\texttt{pr\_m3\_master\_theorem} & \texttt{Mathlib.Computability.AkraBazzi.MasterTheorem} & \texttt{pr\_m1}, \texttt{pr\_m2} & $594$ & $100$ & \textbf{Yes} & Verified in repo \\
\midrule
\texttt{pr\_r1\_sine\_and\_*} & \texttt{Mathlib.Analysis.Complex.SineAndPhragmenLindelof} & None (Root B1) & $569$ & $100$ & \textbf{Yes} ($3$ imports) & Verified in repo \\
\texttt{pr\_r2\_carlson\_uniqueness} & \texttt{Mathlib.Analysis.Complex.Carlson} & \texttt{pr\_r1} & $496$ & $100$ & \textbf{Yes} & Verified in repo \\
\texttt{pr\_r3\_hardy\_strip\_master} & \texttt{Mathlib.Analysis.MellinTransform.RamanujanMaster} & \texttt{pr\_r1} & $526$ & $100$ & Mellin/Bochner & Verified in repo \\
\texttt{pr\_r4\_borel\_ramanujan\_*} & \texttt{Mathlib.Analysis.MellinTransform.BorelRamanujan} & \texttt{pr\_r2}, \texttt{pr\_r3} & $436$ & $99$ & Mellin + Measure & Verified in repo \\
\texttt{pr\_r4\_.../MathlibTest} & \texttt{MathlibTest.RamanujanMasterTest} (Test Suite) & \texttt{pr\_r4} & $308$ & $99$ & Test witnesses & Verified in repo \\
\bottomrule
\end{tabular}%
}
\caption{Modular sub-$600$-LOC import-isolated dependency DAG in \texttt{TWildberger/lean-algo-theorems} (\texttt{bc7a556}).}
\label{tab:7pr-dag}
\end{table}

\section{Conclusion}

By decoupling discrete Mean-Value telescoping from Lebesgue integration while grounding complex Mellin interpolation in anisotropic Phragm\'{e}n--Lindel\"{o}f bounds and type-$\pi$ boundary counterexamples, \texttt{AlgoTheorems~v0.4.0} formalizes the three Akra--Bazzi extensions outlined in \texttt{Mathlib}'s documentation, establishes Carlson's right-half-plane uniqueness theorem alongside Hardy's strip and Borel--Laplace Ramanujan Master Theorems, proves oracle-model comparison lower bounds via \texttt{OracleProg $\to$ DecisionTree} reification, and provides an import-isolated sub-$600$-LOC staging decomposition separating discrete recurrence asymptotics from complex Mellin integration.

\end{document}